\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,tikz,microtype}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Simultaneous patience in matrix games},pdfauthor={Obinna Okechukwu}}
\definecolor{accent}{HTML}{006965}
\definecolor{warm}{HTML}{A04416}
\definecolor{ink}{HTML}{172E42}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\one}{\mathbf 1}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\mt}{^{\mathsf T}}

\newcommand{\mk}[1]{\left\lVert#1\right\rVert_{\max}}
\newcommand{\F}{\mathbb F}
\newcommand{\ph}{\Phi_q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\HH}{\mathcal H}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\topic}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\title{Simultaneous patience in matrix games}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
How small a probability can a matrix game force both players to use? For payoffs in \(\{0,\ldots,q\}\), let \(P_q(n)\) be the largest patience required of both players for optimal play in an \(n\times n\) game. We prove that \(P_q(n)^{1/n}/\sqrt n\) tends to \(q/2\) for every fixed positive integer \(q\). The limit persists under uniqueness and full support. Each payoff entry can be computed in time polynomial in \(\log n\) and \(\log q\).

More generally, forcing \(k\) rare actions on each side changes the effective dimension from \(n\) to \(n-k\). Using Kolpakov's bound on gaps between Hadamard orders, we determine the logarithm of the extremal cost to within \(O(\log^2 n)\), uniformly in \(k\) and for polynomially bounded \(q\). A different construction gives a single game with the optimal leading profile at all ranks. For exact stationary play in fair reachability games with one nonabsorbing state, the two strategy denominators share a single determinant bound. The corresponding root scale is \(\sqrt q\,n^{1/4}\).
\end{abstract}


\section{How rare can optimal play be?}
A player who can choose among several optimal strategies may be able to avoid a rare action. For example, when an optimum uses one of two identical rows and omits the other, one can transfer an arbitrarily small mass to the unused copy. The resulting probability says little about the demands of optimal play. We ask how small a positive probability \emph{every} optimal strategy must use, and we require the same game to impose this constraint on both players.

Fix a positive integer \(q\). A grid game has payoff matrix \(G\) with entries in \(\{0,1,\ldots,q\}\). The row player maximizes \(x\mt Gy\) and the column player minimizes it, with both distributions written as columns. Let \(v(G)\) denote the value. The \emph{patience} of a distribution is the reciprocal of its smallest positive entry. Write \(\tau_R(G),\tau_C(G)\) for the least patience among optimal strategies of the respective players. Define
\[
 P_q(n)=\max_{G\in\{0,\ldots,q\}^{n\times n}}\min\{\tau_R(G),\tau_C(G)\}.
\]
Let \(U_q(n)\) denote the same maximum over games with a unique equilibrium in which both players use every action.

\begin{theorem}[Simultaneous patience]\label{limit}
For every fixed \(q\ge1\),
\[
 \lim_{n\to\infty}\frac{U_q(n)^{1/n}}{\sqrt n}
 =\lim_{n\to\infty}\frac{P_q(n)^{1/n}}{\sqrt n}=\frac q2 .
\]
For large \(n\) a deterministic construction with entry time polynomial in \(\log(2nq)\) gives unique fully mixed strategies \(x,y\) satisfying
\begin{equation}\label{mid}
 \min_i x_i=\min_j y_j=2v(G)-q
 =\left(\frac{2}{q\sqrt n}\right)^n\exp(o(n)).
\end{equation}

\end{theorem}

For a small illustration of the identity in \eqref{mid}, take
\[
 G=\begin{pmatrix}0&1&1&1\\1&1&0&0\\1&0&1&0\\1&0&0&1\end{pmatrix},
 \qquad x=y=\tfrac15(2,1,1,1)\mt .
\]
Every pure response earns \(3/5\). Against a fully mixed optimum all pure actions must tie, and here the equations force the last three probabilities to agree and the first to be twice as large. The minimum \(1/5\) is exactly twice the distance of the value from \(1/2\). The construction below makes this distance exceptionally small while retaining the same rigidity.

\subsection{The simultaneous problem}
Hansen, Ibsen-Jensen, Podolskii and Tsigaridas~\cite{hipt} distinguish the cost for one designated player from the smaller of the two costs in a single game. This distinction matters already for binary payoffs. Two games with large costs on opposite sides can be combined, but doubling the dimension loses half the leading term in the logarithm. Table~\ref{history} gives the comparison. Translating the grid for \(q=2\) by \(-1\) gives win--lose--draw payoffs.

\begin{table}[ht]
\centering
\caption{Base-two logarithms of simultaneous patience, with \(a_n=\tfrac12 n\log_2 n\). The earlier column records lower bounds from \cite[Theorem~2 and Corollary~3]{hipt}. In the binary case the leading coefficient doubles. In the ternary case the improvement is in the linear term.}\label{history}
\begin{tabular}{@{}lll@{}}\toprule
Payoffs & Earlier lower bound & Theorem~\ref{limit}\\ \midrule
Win--lose & \(a_n/2-5n/4+o(n)\) & \(a_n-n+o(n)\)\\
Win--lose--draw & \(a_n-2n+o(n)\)& \(a_n+o(n)\)\\ \bottomrule
\end{tabular}
\end{table}

Theorem~4 of \cite{hipt} already attains \(a_n-n+o(n)\) for \emph{one} player in binary games at powers of two, with efficient access to individual entries. Their matrix switching argument gives a simultaneous bound for three payoffs by choosing row and column signs. We retain the original grid, require strict positivity on both sides, and attain the limit along the full sequence. The determinant upper bound also applies to each player separately, so the limit for a designated player is the same.

\subsection{The rest of the probability list}
Write \(p_{(1)}\le\cdots\le p_{(s)}\) for the positive coordinates of a strategy, with repetitions. Its rank-\(k\) cost is \(1/p_{(k)}\) if \(s\ge k\) and zero otherwise. This last convention is essential. A player able to use fewer than \(k\) actions cannot be forced to use \(k\) rare ones. For an \(m\times n\) game let \(P_{q,k}(m,n)\) be the maximum over games of the smaller of the two infima of this cost over optimal strategies. Use \(U_{q,k}(N)\) for the square, unique fully mixed version. In particular \(P_{q,1}(n,n)=P_q(n)\).

Set \(N=\min(m,n)\) and \(d=N-k\). All logarithms are natural unless marked otherwise. Put
\[
 \ph(d)=d\log(q\sqrt d/2)\quad(d\ge1),\qquad \ph(0)=0.
\]
Throughout the uniform estimates \(C>0\) is fixed, \(1\le q\le N^C\) is integral, and \(1\le k\le N\).

\begin{theorem}[Prescribed rank]\label{rank}
For each fixed positive integer \(A\), both \(Z=P_{q,k}(m,n)\) and \(Z=U_{q,k}(N)\) satisfy
\begin{align}
 \log Z&=\ph(d)+O_{A,C}\bigl(N/\log^A(2N)\bigr),\label{localrate}\\
 \log Z&=\ph(d)+O_C\bigl(\log^2(2N)\bigr).\label{sharprate}
\end{align}
The lower bound in \eqref{localrate} has a deterministic entry algorithm polynomial in \(\log(2mnq)\) for fixed \(A\). The proof of \eqref{sharprate} uses Kolpakov's short-interval result~\cite[Corollary~2]{gap}.
\end{theorem}

Why does \(d=N-k\) enter the formula? Set aside the \(k\) smallest coordinates of an extreme optimum. The remaining coordinates solve an integer system with at most \(N-k\) unknowns and a right side controlled by the mass set aside. The lower bound reverses the allocation. We spend about \(N-k\) coordinates producing a large normalizing constant and give the remaining actions small positive masses. The errors in Theorem~\ref{rank} are additive in the logarithm. When \(d\) is small the estimate can be coarse, and \eqref{sharprate} does not give a polynomial multiplicative error.

\begin{theorem}[One game for all ranks]\label{profile}
For all sufficiently large \(N\), one \(N\times N\) grid game has a unique fully mixed equilibrium in which, for each player and every \(k\),
\begin{equation}\label{curve}
 \log(1/p_{(k)})=(N-k)\log(q\sqrt N/2)+O_C(N\log\log N).
\end{equation}
\end{theorem}
Here the game is chosen before the rank. Replacing \(\sqrt N\) by \(\sqrt{N-k}\) in the main term costs at most \(N/(2e)\), with the endpoint read by continuity. Dividing by \(N\log(q\sqrt N/2)\) gives the limiting line \(1-k/N\) uniformly. This absolute error allows a large relative error near rank \(N\).

\subsection{Where the large numbers enter}
Graham and Sloane~\cite[\S VIII]{gs} and Alon and V\~u~\cite{av} studied how large an inverse entry of a binary matrix can be. A cofactor of order \(d\) has size at most \(\exp(\ph(d)+O(\log(2d)))\). To use this much of the determinant bound one needs a large minor in a matrix of very small determinant. Even then an inverse entry alone does not produce an equilibrium. The two vectors of row and column sums of the inverse must have the right signs and each must contain a small nonzero entry.

We use two constructions, for different purposes.
\begin{itemize}
\item Section~\ref{walk} orders orthogonal directions by an Euler tour. Each step multiplies a coefficient by \(qr/2\) using blocks of side \(r\). There are nearly \(r^2\) steps. The first visit to each vertex determines the signs needed by both players. This proves Theorem~\ref{limit} without any result on short intervals.
\item Sections~\ref{primitive}--\ref{assembly} begin with almost the full volume of a Hadamard matrix. We retain this volume while making the maximal minors coprime, then convert the resulting inverse into a game at a cost of only logarithmically many extra actions. This route gives \eqref{sharprate}. Joining several shorter shifts and applying the same conversion gives Theorem~\ref{profile}.
\end{itemize}

The identity \eqref{mid} links a biased game to two weighted voting rules. Section~\ref{uses} also gives a binary bimatrix extension with nonconstant total payoff. Exact fairness leads in a different direction. In Section~\ref{fair} a single cofactor bounds the \emph{product} of two strategy denominators in a reachability game of value \(1/2\). The sharp root scale drops from order \(\sqrt N\) to order \(N^{1/4}\). The appendix gives two reproducible examples.

\section{Upper bounds and the sign conditions}\label{uppersec}
Write \(\one\) for a column of ones, \(J=\one\one\mt\) with dimensions determined by context, and \(\mk B=\max_{ij}|B_{ij}|\). All strategies are column vectors. Absolute values and inequalities on vectors are coordinatewise.

\subsection{How many coordinates can be small?}
The basic-solution approach goes back to Shapley and Snow~\cite{ss}. For the patience bound see \cite[Proposition~1 and Theorem~7]{hipt}. We give the argument with the rank dependence exposed.

The usual finite minimax equality follows by separating two sets. Indeed, if the row guarantee were below \(t\) and the column guarantee above it, the compact convex set of \(G\mt x\) for row distributions \(x\) would miss \(z\ge t\one\). At nearest points \(u,z\), clipping gives \(a=z-u\ge0\), \(a\ne0\), and \(a\mt z=t\one\mt a\). Varying \(u\) towards any \(G\mt x\) gives \(a\mt G\mt x\le a\mt u<a\mt z\). Normalizing \(a\) contradicts the column guarantee. Denote the common value by \(v(G)\).

\begin{lemma}\label{vertex}
Each player has an extreme optimal distribution with at most \(N\) positive entries. Each such distribution and the value have a common denominator at most
\[
 \HH_q(N)=\sqrt N(1+Nq^2/4)^{N/2}.
\]
For any such distribution with support size \(s\), and \(1\le k\le s\), put \(b=s-k\). Then
\begin{equation}\label{order}
 1/p_{(k)}\le k(1+bD_b),\qquad D_b=(q/2)^b(b+1)^{(b+1)/2}.
\end{equation}
\end{lemma}
\begin{proof}
\topic{Active constraints.} Maximize \(v\) subject to \(G\mt x\ge v\one,\ \one\mt x=1,\ x\ge0\). An extreme optimal solution exists by successively maximizing coordinates on the compact optimal face. On a support of size \(s\), the normalization and \(s\) tight payoff equations can be chosen independent. Otherwise a small perturbation preserving the tight constraints in both directions contradicts extremality. Thus \(s\le N\). Center the payoff columns of this linear system by adding \(q/2\) times its column of coefficients of \(v\). In the resulting array the normalization row has length \(\sqrt{s}\), and each other row has length at most \(\sqrt{1+sq^2/4}\). Hadamard's inequality therefore bounds the absolute determinant by
\[
 \HH_q(N)=\sqrt N(1+Nq^2/4)^{N/2}.
\]
The original system was integral. Cramer's rule bounds the common denominator, individual reduced denominators and patience by this number. Apply the same proof to \(qJ-G\mt\) for the column player.

A common denominator treats all coordinates alike. For a rank bound we instead compare the mass carried by two parts of the support.

\topic{A stronger bound when many actions are rare.} Subtract one of the selected payoffs from each of the other \(s-1\) payoffs to get \(Rx=0\) on the support. The matrix \(R\) has rank \(s-1\), with kernel spanned by \(x>0\). Any proper subset of its columns is independent. Suppose \(k\le s\), set \(b=s-k\), and keep the \(b\) largest coordinates on the left. Select \(b\) rows giving an invertible square system there. Every determinant obtained by replacing one retained column by an omitted one is bounded by
\[
 D_b=(q/2)^b(b+1)^{(b+1)/2}.
\]
Indeed, restore the common reference payoff row, add a column of ones, and center the other columns by subtracting \(q/2\). Expansion after differencing gives the original determinant up to sign. The product of the column lengths gives \(D_b\).

Each column replacement uses the same reference row. In particular centering costs only \(q/2\) per column, whereas bounding the differences one at a time would cost \(q\). Let \(a\) be the sum of the \(k\) omitted coordinates. By multilinearity of the numerator in Cramer's rule and integrality of the nonzero denominator, each retained probability is at most \(aD_b\). Hence
\[
 1\le a(1+bD_b)\le k p_{(k)}(1+bD_b).
\]
This also holds for \(b=0\).
\end{proof}

For \(s<k\) the cost is zero. Otherwise \(b\le d\), and \(bD_b\) is increasing in integer \(b\ge0\), as seen by taking successive ratios. Since
\(\log D_d=\ph(d)+O(\log(2d))\) for \(d\ge1\), we obtain
\begin{equation}\label{up}
 \log U_{q,k}(N),\ \log P_{q,k}(m,n)\le\ph(d)+O(\log(2N)).
\end{equation}
Positivity of the maxima follows from the identity game on the smaller side, extended as below. For \(d=0\) use \eqref{order} directly. The support bound concerns extreme strategies. An arbitrary optimum may use more actions.

\topic{Rectangular extension.}
A square game of value strictly between \(0\) and \(q\) can be enlarged on the longer side by adding zero rows or constant \(q\) columns. The original optimal strategies with zeros appended still achieve the value. An optimal opponent from the core makes every added action strictly worse than the value, so no optimum uses it. This preserves uniqueness and the positive lists. For a one-action core only the trivial lower bound of one is needed.

\subsection{A common border for both constructions}\label{bordersec}
We will solve two linear systems with prescribed signs. The reason is that a positive solution of \(DY=\one\) equalizes the rows, and a positive solution of \(D\mt X=\one\) equalizes the columns. We also need a unit coordinate in each vector, since a large sum alone need not imply high patience.

\begin{lemma}[Border identity]\label{border}
Let \(C_0\) be an invertible square grid matrix. Take binary vectors \(I_0,J_0\) of its order and a sign \(\delta\). Set
\[
 H=\begin{pmatrix}q&q\one\mt\\q\one&qJ-2C_0\end{pmatrix},
 \quad D=-\delta\,\diag(1,\one-2J_0)H\diag(1,\one-2I_0),
 \quad G=(qJ+D)/2 .
\]
Then \(G\) is a grid game. For \(z=C_0^{-1}J_0\) and \(t=C_0^{-\mathsf T}I_0\) we have
\begin{equation}\label{sign}
\begin{aligned}
 Y=D^{-1}\one&=\delta\binom{\one\mt z-1/q}{(2I_0-\one)\odot z},\\
 X=D^{-\mathsf T}\one&=\delta\binom{\one\mt t-1/q}{(2J_0-\one)\odot t},
\end{aligned}
\end{equation}
where \(\odot\) denotes coordinatewise multiplication. If \(X,Y>0\) have minimum entry one, then their common sum \(\Lambda\) is the patience of each player, \(2v(G)-q=1/\Lambda\), and \(X/\Lambda,Y/\Lambda\) form the unique equilibrium.
\end{lemma}
\begin{proof}
Negating an entry of \(D\) complements the corresponding payoff in the grid. Before sign changes the only possible payoffs are the entries of \(C_0\), their complements, and the endpoints. Subtraction of the first row of \(H\) from the others leaves the invertible block \(-2C_0\). To solve for \(Y\), remove the column signs by setting \(u=\diag(1,\one-2I_0)Y\). Then \(Hu=-\delta(1,\one-2J_0)\). The same subtraction gives the lower part \(-\delta z\), and the first equation determines the top entry. Transposition gives \(X\).

Both sums equal \(\one\mt D^{-1}\one\). After normalization the payoff in \(D\) is \(1/\Lambda\) against every pure reply. Every optimum must make all the opposing inequalities tight, since the opposing distribution just exhibited is strictly positive. Invertibility now forces the two distributions, and the affine change of payoffs gives the value in \(G\).
\end{proof}

The two sign vectors in \eqref{sign} are coupled. Choosing \(I_0\) to correct the signs of \(z\) changes the right side defining \(t\). In the next section a particular matrix resolves both choices by inspection. Section~\ref{conversion} treats arbitrary unimodular grid matrices.

\section{A deterministic game from an Euler tour}\label{walk}
To see where the scale in Theorem~\ref{limit} comes from, consider the shift \(S e_i=e_{i+1}\) on \(s\) coordinates, with the last vector sent to zero. The inverse of \(I-bS\) is
\[
 I+bS+\cdots+b^{s-1}S^{s-1}.
\]
At \(s\) close to \(N\) and \(b\) close to \(q\sqrt N/2\), the last term has the desired size. The coefficient \(b\) itself is much too large for the payoff grid. We realize this shift in an orthogonal basis whose vectors have squared length \(r\), with \(r\) close to \(\sqrt N\).

\subsection{One block for each step}
\topic{The geometry of the construction.} Take a sign matrix of order \(r\ge4\) with orthogonal columns and first row and column all ones. Set \(s=r(r-1)\), \(b=qr/2\). Make \(r\) groups of \(r\) coordinates, numbered from zero. Traverse a closed walk using each directed edge between distinct groups exactly once. Label the \(r-1\) departures from group \(g\) by the nonconstant sign columns in increasing order of the destination, skipping \(g\). Let \(g_i\) be the departing group and \(h_i\) the associated column supported on that group, for \(0\le i<s\).

Start \(A_*\) at the identity. For each \(i<s-1\) set its block in row group \(g_{i+1}\) and column group \(g_i\) to
\begin{equation}\label{block}
                 (q/2)(J_r-\widehat h_{i+1}\widehat h_i\mt).
\end{equation}
Hats denote restriction to the indicated group. Omit the closing edge. All blocks used are distinct and off the diagonal. Let \(E\) copy group constants, and \(F\) read the first coordinate per group. Set
\[
       A_0=\begin{pmatrix}A_*&E\\ F&0\end{pmatrix},\qquad
       A=A_0\oplus I_p,\qquad N=r^2+r+p+3.
\]
We call the \(r\) auxiliary indices in \(A_0\) \emph{pins}. In the basis consisting of the \(h_i\), group constants and pins, the matrix \(A_0\) has blocks
\[
 \begin{pmatrix}I-bS&0&0\\0&W&I_r\\ *&I_r&0\end{pmatrix},
 \qquad Sh_i=h_{i+1},\quad Sh_{s-1}=0.
\]
Indeed the \(J_r\) terms vanish on zero-sum vectors, the squared column lengths are \(r\), and \(FE=I_r\). The matrix \(W\) has diagonal one, off-diagonal \(b\) except for the omitted edge where it is zero. Hence \(|\det A|=1\).

In particular \(A_0\) has an inverse entry of magnitude at least \(b^{s-1}/r\). Extend \(h_0,h_{s-1}\) by zeros on the pins. The pairing \(h_{s-1}\mt A_0^{-1}h_0\) equals \(rb^{s-1}\), and is a signed sum of \(r^2\) entries. Figure~\ref{matrixfig} illustrates the change of coordinates.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\begin{scope}[x=.23cm,y=-.23cm]
\foreach \i/\j in {0/0,1/1,2/2,3/3,4/4,5/5,6/6,7/7,8/8,9/9,10/10,11/11,12/12,13/13,14/14,15/15,0/6,0/7,1/4,1/5,2/6,2/7,3/4,3/5,4/10,4/11,5/10,5/11,6/8,6/9,7/8,7/9,8/5,8/6,9/5,9/6,10/4,10/7,11/4,11/7,4/14,4/15,5/12,5/13,6/12,6/13,7/14,7/15,12/5,12/7,13/5,13/7,14/4,14/6,15/4,15/6,4/2,4/3,5/0,5/1,6/2,6/3,7/0,7/1,0/9,0/10,1/9,1/10,2/8,2/11,3/8,3/11,8/13,8/14,9/12,9/15,10/12,10/15,11/13,11/14,12/9,12/11,13/8,13/10,14/8,14/10,15/9,15/11,8/1,8/2,9/0,9/3,10/1,10/2,11/0,11/3,0/13,0/15,1/12,1/14,2/12,2/14,3/13,3/15}{\fill[accent] (\i,\j) rectangle ++(1,1);}\foreach \i/\j in {16/0,16/1,16/2,16/3,17/4,17/5,17/6,17/7,18/8,18/9,18/10,18/11,19/12,19/13,19/14,19/15,0/16,4/17,8/18,12/19}{\fill[warm] (\i,\j) rectangle ++(1,1);}
\foreach \i in {0,...,20}{\draw[white,very thin] (0,\i)--(20,\i) (\i,0)--(\i,20);}
\foreach \i in {0,4,...,20}{\draw[ink!60] (0,\i)--(20,\i) (\i,0)--(\i,20);}
\node at (10,-1.7) {\(A_0\) in ordinary coordinates};
\node at (18,21.2) {pins};
\draw[ink,densely dashed] (12.2,.2) rectangle (15.8,3.8);
\end{scope}
\draw[ink,-{Stealth},thick] (5,-2.3)--(6.6,-2.3);
\begin{scope}[xshift=7cm,x=.38333cm,y=-.38333cm]
\foreach \i in {0,...,11}{\fill[accent] (\i,\i) rectangle ++(1,1);}
\foreach \i in {0,...,10}{\fill[warm] (\i,\i+1) rectangle ++(1,1);}
\foreach \i in {0,...,12}{\draw[ink!23,very thin] (0,\i)--(12,\i) (\i,0)--(\i,12);}
\node at (6,-1) {Zero-sum block \(I-2S\)};
\node at (6,12.8) {tour order};
\end{scope}
\end{tikzpicture}
\caption{The case \(r=4,\ q=1\) with Walsh columns. On the left each colored square is a one. The rust entries are the pins, and the dashed block omits the closing edge. On the right the teal diagonal is one and the rust subdiagonal is \(-2\). Omitting the edge turns a cycle into a shift, so the last inverse coefficient is \(2^{11}\).}\label{matrixfig}
\end{figure}

\subsection{The first departure fixes both signs}
\begin{proposition}\label{tourgame}
For every such \(r\), \(q\ge1\) and integer \(p\ge0\), there is a grid game of order \(N=r^2+r+p+3\) with a unique fully mixed equilibrium. On both sides at least \(p+1\) probabilities equal the minimum \(1/\Lambda=2v(G)-q\), where \(\Lambda\ge b^{s-1}\). Each side has a probability at least \(1/4\).
\end{proposition}
\begin{proof}
The pins let us prescribe the first coordinate in each group. When solving forwards, we will translate every group just far enough that all coordinates are negative. When solving backwards, the earliest direction in the group will dominate. This explains the asymmetric choices of \(w\) and \(v\) below.

\topic{Only two auxiliary indices before the border.} Let \(h^{(g)}\) be the first sign column visited at group \(g\), and let \(h_*\) concatenate them. In the order main coordinates, pins, padding define
\[
 w=(0,\one,\one),\quad v=((\one+h_*)/2,0,\one),\qquad
 i=\one-w,\quad j=\one-v .
\]
In \eqref{sign} take \(\delta=1\) and
\[
 C_0=\begin{pmatrix}1&w\mt&0\\0&A&v\\0&0&1\end{pmatrix},\qquad
 I_0=(1,i,1),\qquad J_0=(1,j,1).
\]
Thus every entry of the game is specified using ordinary sign entries and the first departure from each group. In particular no inverse goes into any entry query.

Let \(f=A^{-1}(v-j)\), \(l=A^{-\mathsf T}(w-i)\). We claim
\begin{equation}\label{signlocal}
        \sgn f=w-i,\qquad \sgn l=v-j.
\end{equation}
All padding entries equal one. On the main groups the right hand side for \(f\) is \(h_*\), with pin input \(-\one\). Its zero-sum solution is \(u=\sum_t a_t h_t\), where
\[
 a_{-1}=0,\qquad a_t=b a_{t-1}+[\text{first visit to }g_t].
\]
Since the first coordinate of each sign column is one, \(Fu\) is the sum of the coefficients at each group. The pin equations force the main solution to be \(u-E(\one+Fu)\). It is at most \(-1\) everywhere. The auxiliary solution is \(W(\one+Fu)>0\). This proves the first assertion, and some auxiliary coordinate is at least \(a_{s-1}\ge b^{s-1}\).

For the transpose calculation let \(L_g=r+\sum_c W_{cg}\). The main right hand side is now \(-\one\) and the pin input \(\one\). The group sums of the main solution are one. Summing its equations in each group gives the pin solution \(-L\). Pairing the main equations with \(h_t\) now yields
\[
 l_{\rm main}=\frac1r\left(\one+\sum_{t=0}^{s-1}c_t h_t\right),
 \qquad c_s=0,\quad c_t=L_{g_t}+b c_{t+1}.
\]
In a group first visited at \(t\), the positive coefficient \(c_t\) dominates every other contribution. Consecutive visits there are separated by at least two steps, so the later coefficients sum to at most \(c_t/(b^2-1)\le c_t/3\), while \(c_t\ge r\). This proves \eqref{signlocal}.

\topic{Checking the border.} The vectors in \eqref{sign} are computed from
\[
       z=(1+w\mt f,-f,1),\qquad t=(1,-l,1+v\mt l).
\]
Every coordinate after applying its indicated sign has magnitude at least one by \eqref{signlocal} and integrality. The top entries in \eqref{sign} are \(2-1/q-i\mt f\) and \(2-1/q-j\mt l\), both at least one. Each strategy has a unit mass, and
\[
 \Lambda=4-1/q+2(w-i)\mt f
         =4-1/q+2\|f\|_1=4-1/q+2\|l\|_1 .
\]
Thus the equilibrium is unique and fully mixed with \(\Lambda\ge b^{s-1}\). Each side has at least \(p+1\) unit masses. On each side the top coordinate and the larger of the two added coordinates together carry mass \(3-1/q+\|f\|_1\ge\Lambda/2\), so each side has an action of probability at least \(1/4\). Its largest-to-smallest ratio is at least \(\Lambda/4\). \end{proof}

\topic{The size loss.} Even at \(p=0\), the shift has \(r(r-1)-1\) multiplications at order \(r^2+r+3\). This estimate alone loses \(O_C(\sqrt N\log N)\) in the logarithm. This loss counts directions outside the shift. It is independent of the tour and need not be intrinsic to the game problem.

\subsection{Computing a payoff without following the tour}
\topic{The walk.} For \(a=1,\ldots,r-1\) in sequence, travel from \(0\) to \(a\), make a round trip from \(a\) to each \(b>a\) in increasing order, then return to zero. This uses both directions of every pair. The first destination from group \(1\) is \(2\), and from every other group it is \(1\). The successor to an arrow \(a\to b\) has target
\[
 \begin{cases}
 (b+1)\bmod r &a=0,\\
 a+1 & b=0,\ a<r-1,\\
 \text{omitted}& b=0,\ a=r-1,\\
 a &0<a<b,\\
 (a+1)\bmod r&0<b<a.
 \end{cases}
\]
Thus \eqref{block} uses two sign queries. Border signs and the two auxiliary indices cost at most a constant number more.

\begin{lemma}[Available orders]\label{orders}
For every fixed positive integer \(A\) and all sufficiently large \(R\), there is a normalized Hadamard matrix of order \(r\le R\) with
\[
 R-r=O_A(R/\log^{A+1} R).
\]
Its order and any specified entry are computable in \(\mathrm{poly}_A(\log R)\) bit operations.
\end{lemma}
\begin{proof}
A power of two alone can leave a factor of almost two unused. We fill this logarithmic gap by a sequence of successively smaller adjustments. They use the two classical finite-field constructions of Paley~\cite{paley}, which we detail to account for the cost of an entry query.

\topic{Choosing the order by integer arithmetic.} Put \(h_a=3^a+1\) for odd \(a\). Besides powers of two we use orders \(36\) and \(h_a\). For \(a=2j+1\), replacing a factor \(4h_{a+2}\) by \(36h_a\) increases the order by a ratio \(1+8/(27\cdot9^j+1)\). Its logarithm \(\lambda_j\) satisfies \(0<\lambda_{j-1}\le9\lambda_j\) by concavity, and \(12\lambda_0>\log 2\).

Use twelve copies of \(4h_{2j+3}\) per \(j\ge0\) for all \(9^j\le(\lfloor\log_2 R\rfloor+1)^{A+1}\). Their total log size is \(O_A((\log\log R)^2)\), so they fit eventually. For smaller \(R\) use the longest initial segment that fits. Multiply by the largest power of two keeping the product at most \(R\). Process the levels in increasing order, making every replacement that fits. Before level zero the logarithmic deficit is below \(\log 2\). At every later level it starts below \(\lambda_{j-1}\le9\lambda_j\) by induction. Hence twelve copies suffice to bring the deficit below \(\lambda_j\). The final \(9^j\) is within a factor of nine of the cutoff for all sufficiently large \(R\). Thus \(R-r=O_A(R/\log^{A+1} R)\).

\topic{Supplying the sign queries.} For \(h_a\), work in the field with \(3^a\) elements. Such a field is given by the roots of \(X^{3^a}-X\) in a splitting field, closed under arithmetic by Frobenius and distinct by the derivative. There is an element of degree \(a\), since the proper subfields together have size at most \(\sum_{j\le a/2}3^j<3^a\) (a subfield of size \(3^j\) consists of roots of \(X^{3^j}-X\)). Enumerate monic polynomials and test divisibility to find an irreducible of degree \(a\). This costs \(\mathrm{poly}(3^a)\), hence \(\mathrm{poly}_A(\log R)\).

Write \(Q_{xy}=\chi(x-y)\) for the quadratic character, with \(\chi(0)=0\). The nonzero squares have index two by pairing \(x,-x\), so \(\chi\) is multiplicative with sum zero. Thus \(Q\) has zero row sums and \(QQ\mt=uI-J\) over a field of odd size \(u\), since \(x/(x+c)\) runs over all values except one for \(c\ne0\), omitting \(x=-c\). For \(u=3^a\), \(Q\mt=-Q\) since \(4\nmid u-1\), excluding an element of order four. Border \(Q-I\) with ones. For \(u=17\), \(4^2=-1\) in the field. Border \(Q\) symmetrically with ones and a zero corner to obtain \(S^2=17I\). Then \(\left(\begin{smallmatrix}S+I&S-I\\S-I&-S-I\end{smallmatrix}\right)\) has orthogonal sign columns. Normalize first rows and columns. Tensor entries multiply in mixed radix and Walsh entries use parity of a bitwise intersection. All steps take polynomial time in the input bit length. 
\end{proof}

\begin{proof}[Proof of Theorem~\ref{limit} and of \eqref{localrate}]
First take \(k=1\) and let \(R\) be the largest integer satisfying \(R^2+R+3\le N\). Lemma~\ref{orders} gives \(r\), and Proposition~\ref{tourgame} fills the unused positions. We have
\[
 N-r(r-1)+1=O_A(\sqrt N+N/\log^{A+1} N),\qquad
 \log(\sqrt N/r)=O_A(N^{-1/2}+\log^{-A-1}N).
\]
Multiplication by \(\log(q\sqrt N/2)=O_C(\log N)\) in the first estimate shows that \((s-1)\log b\ge\ph(N)-O_{A,C}(N/\log^A N)\). The denominator bound of Lemma~\ref{vertex} supplies the reverse estimate. Taking \(N\)-th roots proves Theorem~\ref{limit}, including \eqref{mid}.

For a prescribed rank choose the order using \(d+1\) in place of \(N\), but pad the matrix to the full size \(N\). Then \(p\ge k-1\). Thus the \(k\)-th smallest entry on either side is still a unit mass divided by \(\Lambda\). If \(d\ge\sqrt N\), then \(q\le(d+1)^{2C}\) and the preceding estimate at size \(d+1\) applies, since the lower bound on \(\Lambda\) is independent of the padding. If \(d<\sqrt N\), then \(|\ph(d)|=O_C(\sqrt N\log(2N))\), and cost at least one suffices. Use \(qI_N\) when \(d+1<23\), the smallest size supporting \(r=4\). Use the rectangular extension of Section~\ref{uppersec} when needed. All choices and indices use integers with \(O(\log(2mnq))\) bits, and no step requires computing an equilibrium.
\end{proof}

\begin{corollary}\label{inv}
Among nonsingular grid matrices of order \(m\), the largest \(\log\mk{A^{-1}}\) equals \(\ph(m)+O_{A',C}(m/\log^{A'}(2m))\) for any fixed positive integer \(A'\). The same holds on restricting to unimodular matrices.
\end{corollary}
\begin{proof}
The lower bound follows from the pairing preceding Figure~\ref{matrixfig}, choosing \(r\) as above and filling with an identity. For the upper bound, every grid minor of order \(j\) is bounded by \(D_j\) from \eqref{order}. For the minor \(B\) form
\[
 \begin{pmatrix}1&\one\mt\\ (q/2)\one&(q/2)J-B\end{pmatrix}.
\]
Subtracting multiples of the first row gives determinant \(\pm\det B\), and the row lengths give \(D_j\). Divide a cofactor by \(|\det A|\ge1\).
\end{proof}

\section{Keeping a large minor while removing common factors}\label{primitive}
The tour spends \(2r\) dimensions on constants and pins. Even with a perfect choice of order this costs more than the error in \eqref{sharprate}. We now work directly with a large determinant. Its size is useful only to the extent that it survives division by the determinant of the completed matrix.

\topic{Primitive matrices.} A matrix of \(h\) rows and \(h+1\) columns is called primitive if the greatest common divisor of its maximal minors is one. Equivalently it has row rank \(h\) over every prime field. This condition permits an integer completion of determinant one. The challenge is to keep a very large minor at the same time.

\subsection{Relation to random integral matrices}
Nguyen and Wood~\cite[Theorem~1.1]{wood} study surjectivity for rectangular random integer matrices with independent identically distributed entries. In our application the means encode a prescribed Hadamard matrix and the probability of changing an entry is only of order \(\log h/h\). The closest precedent is the proof of lower bounds for Davenport constants by Kuhlmann, Oertel and Wengiel~\cite[\S3.1]{kow}. They perturb a scaled Hadamard matrix, append a column, and obtain both surjectivity and a large determinant. Their affine surjectivity theorem \cite[Theorem~3.2]{kow} allows deterministic shifts of polynomial size and Bernoulli changes of probability \(h^{-1/6+\varepsilon}\), for fixed \(0<\varepsilon<1/6\).

Why change this argument? At unit scale, moving all entries inward with probability \(\rho\) shrinks the determinant of the mean by a factor \((1-\rho)^h\). The resulting logarithmic cost in a comparison to the mean is already of order \(h\rho\). This is a limitation of that comparison, not a lower bound on the loss in every sample. We use much sparser changes and reserve a few columns to restore rank. We need only positive probability of success for this particular model, whereas \cite{kow} gives an asymptotic probability. We include the probability estimates since both the density of changes and the cost of returning to the grid enter the error term.

\begin{lemma}\label{primlemma}
Let a Hadamard matrix of order \(h\) be given, that is, a sign matrix whose columns are orthonormal after division by \(\sqrt h\). For all large \(h\) and \(0\le\log q\le h\) there is a primitive integer matrix \(B\) of size \(h\times(h+1)\) with
\[
      \log|\det B_{\rm first}|\ge\Phi_q(h)-O(\log h\log(hq)).
\]
Here \(B_{\rm first}\) consists of the first \(h\) columns. All but the last \(65\) columns are in the grid \(\{0,\ldots,q\}\). The remaining entries are integers in \([0,h^{20})\).
\end{lemma}

\begin{proof}
\topic{The experiment.}
Normalize the first column of the Hadamard matrix to ones by changing row signs. Put \(L=64,\ T=\lceil100\log h\rceil\), and let \(\rho=K\log h/h\). The absolute constant \(K\) is chosen sufficiently large below. Assume \(h\) large enough that \(\rho<1/2\) and \(L<T<h/2\). All random choices are independent.
\begin{enumerate}
\item Use the next \(h-T\) sign columns \(H'\) to form \(q(J-H')/2\). Independently move each entry one unit towards the other endpoint with probability \(\rho\).
\item Append \(T-L\) uniformly random binary columns.
\item Append \(L+1\) columns of independent uniform integers in \([0,h^{20})\).
\end{enumerate}
With high probability the first group retains its volume. The middle group improves the rank estimates when few dimensions remain. Only the constant number of final columns need a large alphabet.

\topic{Why two losses matter.}
Expose columns from left to right. For a fixed prime a \emph{loss} means that a column is in the span of its predecessors. At the end the prime is bad exactly when there have been at least two losses. If the first \(j\le h\) columns are independent over \(\R\), the primes with a first loss there divide any chosen nonzero minor on those \(j\) columns. There are at most \(h^3\) such primes for large \(h\), since every minor has \(O(h^2)\) bits.

The list is computed from the observed prefix and contains all primes whose first loss occurs at this step. The next column is still independent of the revealed history. This order of conditioning is essential. No distribution theorem about random integer matrices is assumed.

The next two estimates explain why the sparse perturbation suffices. A relation using few rows can be ruled out simultaneously for all primes. Once every relation uses many rows, several independent equations can be tested using disjoint sets of variables.

\topic{A simultaneous support bound.} With probability \(1-o(1)\), every nonzero vector normal to the first \(h/2\) columns, over \emph{any} prime field, has more than \(\delta h\) nonzero coordinates, for some absolute \(\delta>0\). A Hadamard order \(h>1\) is even by orthogonality.

For a linear form with \(t\) nonzero coefficients, any specified atom on a fresh sparse column has probability at most \(\exp(-c\min(t\rho,1))\) for an absolute \(c>0\). Condition outside \(\min(t,\lfloor1/\rho\rfloor)\) of these coordinates. No change and exactly one change give disjoint sets of values. Their probabilities are respectively bounded below by a constant and by a constant times \(\min(t\rho,1)\). This works over every field including the rationals.

If the support assertion fails, choose a minimal dependent set of \(t\le\delta h\) rows in those columns over an offending field. Choose \(t-1\) columns witnessing rank \(t-1\) on the set. Their signed cofactors determine a normal, all of whose entries are nonzero over that field. If the rational rank on the set is \(t-1\), the same cofactors give a full-support rational relation. Otherwise one more column gives a nonzero integer determinant divisible by the offending prime. We take a union over these choices, rather than choosing a witness after looking at all columns. For each fixed choice expose the \(t-1\) witnesses, plus the extra witness in the second case. The rational possibility and at most \(h^3\) prime candidates now suffice. Test all other columns independently. The failure probability is at most
\[
 \sum_{1\le t\le\delta h}
 2h^5\binom ht^2\exp\big(-c(h/2-t)\min(t\rho,1)\big).
\]
For \(t\rho\le1\), use \(\binom ht\le h^t\) and take \(K\) large. For \(t\rho>1\), use \(\binom ht\le(eh/t)^t\) and take \(\delta\) small so that \(2\delta\log(e/\delta)<c/4\), with \(\delta<1/8\). The sum tends to zero. We fix \(\delta\) first, then increase \(K\) as needed. The bound \(\binom ht\le(eh/t)^t\) follows from the binomial theorem at \(t/h\).

\topic{A subspace estimate.} Suppose the support bound holds. Select \(d\le T\) independent normals to the current span over \(\F_p\) as rows of \(U\). Among the columns of \(U\) there are \(l\ge\delta h/(2d)\) disjoint bases. Indeed, deleting fewer than \(\delta h\) columns cannot drop the rank, by the support bound. For a fresh column \(X\) with independent signed Bernoulli increments of parameter \(u\le1/2\), plus arbitrary shifts, we have
\begin{equation}\label{concen}
 \PP(UX=0)\le \left(1/p+C_0/\sqrt{ul}\right)^d.
\end{equation}
To see this, average \(\exp(2\pi i a\mt UX/p)\) over uniform \(a\in\F_p^d\). This is the zero indicator by the geometric series. Each coordinate contributes in absolute value at most \(\exp(-c_0 u\|a\mt U_j/p\|_{\R/\Z}^2)\) since its square is \(1-4u(1-u)\sin^2(\pi a\mt U_j/p)\). Here \(\|t\|_{\R/\Z}\) is distance to the nearest integer. Discard columns outside the bases. Apply H\"older with all exponents \(l\) to their \(l\) products. Each basis gives \(d\) independent uniform residues. Hence the bound before estimating the Gaussian sum is \(\big(p^{-1}\sum_{j=0}^{p-1}e^{-c_0ul\|j/p\|_{\R/\Z}^2}\big)^d\). The resulting one-coordinate average is at most \(1/p+C_0/\sqrt{ul}\) by bounding the nonzero Gaussian sum by an integral. This proves \eqref{concen}.

\topic{Accounting for the primes.}
We split the sum at \(h^6\). Below the cutoff we can afford to sum over all primes. Above it we charge a failure only after seeing a first loss.
At steps numbered \(j\le h/2\), membership in the previous span has conditional probability at most \((1-\rho)^{h/2}\) for each prime. Condition on free coordinates in a system of independent linear equations and use the largest atom for each pivot. This is at most \(h^{-20}\) for large \(K\). For \(h/2<j\le h-T\), on the support event, take \(d=T\) in \eqref{concen}. By increasing \(K\) we obtain \((1/2+1/10)^T\le h^{-20}\).

\topic{Large primes.} At a binary step take \(d=h-j+1\in[L+1,T]\) and \(u=1/2\). The bound is \((1/p+O(\sqrt{T/h}))^d\). For primes \(p>h^6\) it is below \(h^{-15}\). At a final large-alphabet step where the previous rank is still below \(h\), one pivot bounds the probability by \(1/p+h^{-20}<2h^{-6}\) for those primes. On real independence of the first \(h\) columns, any bad prime \(p>h^6\) therefore has a first loss witnessed by the prefix list above and a second loss before full rank. Union over both times and the list costs at most \(2h^5h^{-6}=o(1)\). We restrict to the support event only at times after it is observable. Real independence is used to construct a list from the prefix, never as conditioning on future columns.

\topic{Small primes.} For \(p\le h^6\) the sparse steps cost \(o(1)\) in total. The probability of any binary-step loss summed over these primes is below \(0.001\) for large \(h\). For \(p\le h^{1/4}\) sum \((1.1/p)^d\) over integers \(p\ge2,\ d\ge65\). For the rest use \(h^6T(2h^{-1/4})^{65}\). Start the last group with rank \(h-L\). Compare with uniform columns over the field. Each of the last \(h(L+1)\) residues can be coupled to a uniform residue with error at most \(p/h^{20}\) by retaining complete periods. The total coupling error is at most \(h(L+1)h^{12}/h^{20}=o(1)\). In the quotient of dimension \(L\), a uniform \(L\times(L+1)\) matrix fails full row rank with probability at most \(\sum_{d=2}^{L+1}p^{-d}\) by exposing rows. Summing over primes gives at most \(1-1/12+o(1)\), since \(\sum_{j\ge2}1/(j(j-1))=1\) and \(4\) is composite. 

The numerical slack in this last estimate is useful. We need the real determinant and the modular conditions in the same sample, so it suffices that the probability of modular failure leave room for the volume estimate below.

\topic{Volume.} With probability \(1-o(1)\) each row and column of the sparse perturbation \(E\) has \(O(\log h)\) changes by \(\PP(X\ge a)\le\binom ha\rho^a\). Project the first group onto \(-H'/\sqrt h\) to obtain \((q\sqrt h/2)(I+F)\). Then \(\|F\|_2=O(\log h/\sqrt h)\) by the maximum absolute row and column sums of \(E\). Also \(\|F\|_F^2\le4\|E\|_F^2/(q^2h)\) and \(|\mathrm{tr}\,F|\le2\sum_{ij}|E_{ij}|/(qh)\) are \(O(\log h)\). Thus \(\log|\det(I+F)|\ge-O(\log h)\) by the log series, using \(|\mathrm{tr}(F^j)|\le\|F\|_F^2\|F\|_2^{j-2}\) for \(j\ge2\). The series follows by summing the scalar expansion on the eigenvalues, since \(\|F\|_2<1/2\) eventually. Here \(\|\cdot\|_2\) is operator norm and \(\|\cdot\|_F\) Frobenius norm.

\topic{End of the volume argument.} Projection cannot increase volume. For the next \(T\) columns up to column \(h\), the distance of a fresh column from a real span of codimension \(d\) is at least \(1/(3h)\) except with probability \(2^{-d}\) for a binary column or \(h^{-20d}\) for a large-alphabet column. To see this, choose an orthonormal row basis \(U\) of the normal space and a \(d\times d\) column submatrix \(V\) of largest absolute determinant. The entries of \(V^{-1}U\) are bounded by one by column replacement. Hence \(\|V^{-1}\|_2=\|V^{-1}U\|_2\le\sqrt{dh}\). After fixing the other coordinates, at most one assignment of the pivot coordinates can give distance below \(1/(3h)\), since distinct integer vectors are at distance at least one before multiplying by \(V\).

These failures cost at most \(2^{-L}+o(1)\) in all. Multiplying the successive distances proves the required determinant bound, since each of the \(T=O(\log h)\) final factors loses \(O(\log(hq))\) in the logarithm. The total failure probability is at most \(1-1/12+0.001+2^{-64}+o(1)<1\).\end{proof}

\subsection{A unimodular completion}
A coprime list of minors gives a completion immediately, but the coefficients of a B\'ezout identity could be much too large to encode. Reducing the last row in the lattice spanned by the other rows removes this difficulty.

\begin{lemma}\label{unimod}
Under the hypotheses of Lemma~\ref{primlemma}, the following holds.
At order \(h+O(\log(hq))\) there is a grid matrix \(A\) of determinant one with
\[
 \log\mk{A^{-1}}\ge\Phi_q(h)-O(\log h\log(hq)).
\]
\end{lemma}
\begin{proof} Let \(c\) be the cofactor column for an appended last row of the matrix in Lemma~\ref{primlemma}. Its entries have gcd one. By the Euclidean algorithm choose an integer row \(w\) with \(wc=1\). Subtract an integer combination of the first \(h\) rows, rounding the coefficients of the orthogonal projection of \(w\) onto their span. The perpendicular part is \(c\mt/\|c\|_2^2\). The resulting row still pairs to one and has entries bounded by \(1+h\max(q,h^{20})\). The completed matrix has determinant one and last inverse column \(c\).

\topic{Restricting the alphabet.}
A single row of signed integers bounded by \(M\) can be encoded by \(O(\log(2M))\) extra binary equations. Add variables equal to minus the sum of any subset of previous variables, using a diagonal coefficient of one. Negation takes one such operation, copying takes two. Starting at zero, double the running value with a copy, add the positive binary digit sum and subtract the negative digit sum, proceeding from highest bit to lowest. Each step takes at most five operations (one negative digit sum, two for copying, and two for a positive sum). Replace the original row by one selecting the final variable.

The new auxiliary block is unit triangular. Eliminating it gives the original matrix, so the determinant stays one and the old inverse is the leading submatrix of the new inverse. Encode the last row this way, then transpose to encode each of the 65 exceptional columns in turn. All new coefficients are binary. The count of exceptional columns is constant, proving the lemma. \end{proof}

\topic{Comparison with denominator bounds.}
There is another route from a large denominator to a large inverse. In the setting of Prajapati~\cite[Theorem~5.2]{praj}, a binary matrix \(D\) with \(|\det D|=m\) has a coordinate of \(D^{-1}\one\) equal to \(1/m\). Replace the corresponding column by \(\one\). Cramer's rule gives a unimodular matrix, and solving against the removed column gives \(m\) in that coordinate. Thus some inverse entry is at least \(m\) in magnitude divided by the order. In fact this already implies the binary inverse rate in Corollary~\ref{inv}. Choose \(m=\lfloor\exp(\Phi_1(n-\lceil n^{3/4}\rceil))\rfloor\). The order bound in \cite[Theorem~5.2]{praj} is \(R+O(R^{0.525})\), where \(\Phi_1(R)=\log m\), \(R\ge4\). It fits inside \(n\) for large \(n\), so pad by an identity. The logarithmic loss \(O(n^{3/4}\log n)\) is smaller than \(n/\log^{A'}n\) for every fixed \(A'\). The further issue for games is to control two entire vectors of probabilities. We address that issue independently of how the inverse was obtained.

\section{Turning an inverse into two positive strategies}\label{conversion}
A sign choice maximizing a bilinear form can make both sets of signed sums nonnegative, as in the matrix switching argument of Hansen et al.~\cite{hipt}. A zero sum, however, would lose an action. We first choose two integer right sides with enough margin that the subsequent sign choices cannot change any sign. We then encode these right sides using binary matrices whose own signs we can predict.

\begin{lemma}\label{convert}
Let \(A\) be an \(m\times m\) unimodular grid matrix and \(B=A^{-1}\), \(M=\mk B\). Take \(h_0\) with \(4^{h_0}\ge128m\), \(L=6h_0\) and \(T=4\sum_{j=0}^{L/2}4^j\). At order \(n=m+8(L+1)+1\) there is a grid game with unique full equilibrium of common patience \(\Lambda\ge M\). The smallest probability on each side is \(1/\Lambda=2v(G)-q\). Up to normalization, the middle \(m\) coordinates of its strategies are \(|B(v-j)|,|B\mt(w-i)|\), with binary \(i,j\) and
\begin{equation}\label{aim}
 v=Te_b+v_0,\quad w=Te_a+w_0,\quad
 |B_{ab}|=M,\qquad 0\le v_0,w_0\le 16m^2\one .
\end{equation}
Here \(e_a,e_b\) are coordinate vectors. Any maximizer \(a,b\) can be used.
\end{lemma}
\begin{proof}
The first step uses the sign-flip argument of Bang~\cite{bang}, in the form discussed in \cite[Lemma~2.5]{ver}. We identify rows with vectors for inner products.
\topic{Avoiding zero.} For each row of \(B\), divide by its largest absolute entry to get \(u_l\). Center at \(c=Te_b+8m^2\one\). Maximize
\(\|z'\|_2^2\) over \(z'=c+8m\sum_l s_lu_l,\ s_l=\pm1\). Flipping sign \(l\) shows \(s_l\langle z',u_l\rangle\ge8m\|u_l\|_2^2\ge8m\). It suffices to reach \(4m\) instead. Start by maximizing the cross term with \(c\) and flip any sign below \(4m\). The gain is
\[
 256m^2\|u_l\|_2^2-32m s_l\langle z',u_l\rangle.
\]
Each flip therefore gains more than \(128m^2\), and \(\|z'-c\|^2\le64m^5\), so fewer than \(m^3\) flips suffice.

Round to nearest integers to get \(v\). The loss per inner product is at most \(m/2\), and the box \eqref{aim} holds. Thus subtracting any binary \(j\) leaves the signs of \(Bv\) unchanged with magnitudes above one, since \(B\) is integral and nonsingular. Obtain \(w\) identically for \(B\mt\) about \(Te_a+8m^2\one\).

\topic{Finite precision.} The code rounds each normalized entry down to a multiple of \(1/[16(T+32m^2)]\) before the sign search. Each extreme entry of magnitude one stays unchanged. At \(v\), this costs at most \(m(T+16m^2)/[16(T+32m^2)]\le m/16\) in each pairing, within the margin above.

\topic{Encoding the two targets.}
The main terms \(Te_b,Te_a\) must be large, but the perturbations must be independently adjustable in every coordinate. A chain that doubles with alternating signs gives both features. Four positions at each level allow a digit as large as four.

Use levels \(0,\ldots,L\) of four coordinates each. Let \(R^{-1}\) have identity diagonal blocks and \(\diag(J_2,J_2)\) immediately below, with all other blocks zero. Let \(\eta\) be one on even levels and zero elsewhere. On level \(j\), \(R\mt\eta\) equals \(\sum_{k\ge j,\ k\text{ even}}^L(-2)^{k-j}\). Its sign is \((-1)^j\), its last value is one and its even values are \(d_j=\sum_{\ell=0}^{(L-j)/2}4^\ell\).

Choose binary matrices \(U,V\) with four rows per level, putting \(P=RU,\ Q=RV\). To get \(P\mt\eta=w\), use four copies of \(e_a\mt\) on level zero. This supplies \(Te_a\). For each coordinate of \(w_0\), greedily divide by \(d_{2h_0},d_{2h_0+2},\ldots,d_L\), keeping the remainder. Use the quotient as the number of ones at that level in that column. The first divisor exceeds \(16m^2\), and \(d_j=4d_{j+2}+1\) gives digits at most four. All unused positions are zero. Likewise \(Q\mt\eta=v\).

We also need the signs at the auxiliary coordinates. Delaying the digits until level \(2h_0\) makes the contribution of every digit small relative to the first level. Every row of \(P\) on level \(j\) differs from \((-2)^je_a\mt\) by absolute sum at most \((4/3)m2^{j-2h_0}\le 2^j/64\), by summing the contributions of the even digit levels. Likewise for \(Q,e_b\). Thus \(\one\mt P\) differs from \(\gamma e_a\mt\) by at most \(T/32\) in absolute sum, where \(\gamma=4\sum_{j=0}^L(-2)^j\in[T/2,T]\). Each row of \(R\) at level \(j\) has absolute sum below \(2^{j+1}\) and all rows together below \(4T\).

\topic{Closing both sign conditions.} Take \(\delta=\sgn B_{ab}\), \(i=[-\delta Bv>0]\), \(j=[-\delta B\mt w>0]\), \(\theta=[\delta R\mt\eta>0]\), with brackets denoting indicators. In \eqref{sign} use \(I_0=(\eta,i,\theta),\ J_0=(\theta,j,\eta)\) and
\[
 C_0=\begin{pmatrix}R^{-1}&U&0\\0&A&V\mt\\0&0&R^{-\mathsf T}\end{pmatrix},
 \qquad z=\begin{pmatrix}PB(v-j)+R\theta\\-B(v-j)\\R\mt\eta\end{pmatrix}.
\]
The formula for \(t\) reverses the groups and swaps \(B,B\mt\), \(P,Q\), \(v,w\), \(j,i\). The middle and final groups of \(z\) have the required signs after multiplication by \(\delta\). In the first group use \(\|v-j-Te_b\|_1\le16m^3+m\le T/32\) and \(|u\mt Bv'|\le M\|u\|_1\|v'\|_1\). The dominant product is \((-2)^l T B_{ab}\) in every row of level \(l\). At level \(l\) the signed main term after multiplication by \((-1)^l\delta\) is at least
\[
 2^l MT(1-1/32-(1+1/32)/64)>2^{l-1}MT,
\]
dominating \(R\theta\). Finally \(\one\mt P-\one\mt\) is within \(T/16\) of \(\gamma e_a\mt\).
This follows from the bound on \(\one\mt P\) and \(m\le T/32\). To check the top entry, expand
\[
 \one\mt z=(\one\mt P-\one\mt)B(v-j)+\one\mt R\theta+\one\mt R\mt\eta .
\]
The last two terms together have magnitude below \(8T\). Consequently
\[
 \delta(\one\mt z-1/q)\ge MT^2(1/2-1/32-(1+1/32)/16)-8T-1>MT^2/4.
\]
Here \(T\ge4(128m)^3\). The transpose calculation gives the same bound. All inner coordinates are nonzero integers because the three diagonal blocks are unimodular. The last level of \(R\mt\eta\) gives a unit coordinate in each signed vector. Thus Lemma~\ref{border} gives the asserted equilibrium with \(\Lambda\ge M\). \end{proof}

\section{Prescribing a rank or a whole list}\label{assembly}
\subsection{One specified rank}
\begin{proof}[Proof of \eqref{sharprate}]
The external input is the following consequence of Kolpakov \cite[Corollary~2]{gap}. For sufficiently large \(x\), there is a Hadamard order in \([x-O(\log x),x]\). Indeed \cite[Corollary~2]{gap} gives a forward interval of length \(2^{C_1 3^{\log^*x}}=o(\log x)\), so apply it at \(x-\log x\). Here \(\log^*\) counts iterated base-two logarithms to reach at most two.

Reserve the overhead in Lemma~\ref{convert} first. Use the least \(h_0\) with \(4^{h_0}\ge128N\), and \(m_0=N-8(6h_0+1)-1\). Suppose \(d=N-k\ge B_C\log N\), with \(B_C\) a sufficiently large constant. Choose a Hadamard order just below \(d-B_C\log N/2\). Then \(h\ge d/3\), \(\log q\le h\), and Lemma~\ref{unimod} gives a grid matrix of order at most \(m_0-k\), since its overhead is \(O(\log(hq))\). Pad with an identity to \(m_0\). Choose the maximizing entry from the original inverse. Apply Lemma~\ref{convert}.

This is where allowing \(\log q\le h\) in Lemma~\ref{primlemma} matters, since \(q\) can exceed every fixed power of \(d\). On the padding coordinates both unnormalized masses are bounded by \(16m_0^2+1\) by \eqref{aim}. There are at least \(k\) of these on each side, all positive. Thus on this one game the logarithmic cost at rank \(k\) is at least
\[
       \Phi_q(h)-O(\log h\log(hq))-O(\log N)
           \ \ge\ \Phi_q(d)-O_C(\log^2 N).
\]
The last step uses \(d-h=O_C(\log N)\) and the derivative on \([1,N]\). If \(d<B_C\log N\), the identity game has both strategies uniform and \(|\Phi_q(d)|=O_C(\log^2 N)\). Apply \eqref{order} for the upper bound.

The rectangular extension in Section~\ref{uppersec} finishes the proof. A unique fully mixed equilibrium on both sides of a nonsquare game is impossible by Lemma~\ref{vertex}.
\end{proof}

\topic{At rank one.} Since \(\Phi_q(N)-\Phi_q(N-1)=O_C(\log N)\), the rank-one estimate is
\[
         \log P_q(N)=\tfrac12N\log N+N\log(q/2)+O_C(\log^2 N).
\]
\topic{An independent sequence.} For \(h=2^a\) take \(N=h+(20000+1000\lceil C\rceil)a\) for large \(a\), with \(k=1\). The sign matrix comes from tensor powers of \(\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)\). The stated reserve suffices since encoding takes at most five variables per bit per exceptional row or column, the row needs \((\max(20,C)+1)a+O_C(1)\) bits, each exceptional column at most \(20a+1\), and Lemma~\ref{convert} uses \(24a+O(1)\) positions. Identity padding fills any remaining space. This proves the squared-logarithm estimate on that sequence without \cite[Corollary~2]{gap}.

\topic{Exact representation.} For rational optimal play, the worst forced bit length of the largest individual reduced denominator, simultaneously for both players, is \(N\log_2(q\sqrt N/2)+O_C(\log^2(2N))\). A probability \(a/b>0\) costs \(b\ge 1/(a/b)\), and Section~\ref{uppersec} bounds even a common denominator. This concerns exact coordinates. Approximate play is a separate question.

The same estimate holds for the logarithm of the worst forced ratio of largest to smallest positive probability on both sides. Indeed this ratio lies between patience divided by \(N\) and patience for the square games used in the lower bound, and the upper bound on patience applies separately to both players.

\subsection{A single list at all scales}\label{profilesec}
Large inverse entries also occur in lower bounds for integer weights of Boolean functions. For powers of two \(n\), H\aa stad~\cite{hastad} constructed a threshold function on \(n\) inputs requiring a weight of magnitude at least \(n^{n/2}2^{-n-o(n)}\). Babai, Hansen, Podolskii and Sun~\cite[Theorem~3]{bhps} studied exact threshold functions, which test a linear equality rather than an inequality. They showed that a weight of magnitude \(n^{n/2}2^{-2n+o(n)}\) can be necessary. Both questions concern the largest required weight. Here we need control at every rank, for two distributions arising from the same matrix.

One long shift creates a large entry but mixes many powers within each group. We instead join shorter shifts by the inverse multiplication construction of Alon and V\~u~\cite[Lemma~2.3.1]{av}. The last block rows and the first block columns then see only short products, while a corner entry accumulates the entire product. With blocks of order \(N/\log N\) we lose \(O(\log\log N)\) per coordinate in the logarithm of the growth factor and \(O(N)\) by rounding a rank to a block boundary.

\begin{proof}[Proof of Theorem~\ref{profile}]
Reserve the overhead of Lemma~\ref{convert} as in Section~\ref{assembly}, leaving size \(m_0\). Let \(r\) be the largest power of two with \(u=r(r+1)\le m_0/\log N\); thus \(u=\Theta(N/\log N)\). Use \(t=\lfloor m_0/u\rfloor\) copies of the matrix \(A_0\) from Section~\ref{walk}. Its inverse \(B_0\) has maximum absolute entry \(M\) satisfying
\[
 M\ge (qr/2)^{r(r-1)-1}/r,\qquad
 \log M\ge u\log(q\sqrt N/2)-O_C(u\log\log N).
\]
Indeed, pairing the inverse applied to the first sign vector with the last sign vector, extended by zero on pins, gives \(r(qr/2)^{s-1}\) by the shift. This sums \(r^2\) signed entries. The second estimate uses \(r=\Theta(\sqrt{N/\log N})\).

Choose \(|(B_0)_{ab}|=M\). Arrange the copies on the diagonal and put \(e_b e_a\mt\) immediately above each diagonal block. Pad by a final disjoint identity to size \(m_0\). The determinant still has absolute value one. By triangular inversion the block in position \(i,j\) for \(j\ge i\) is
\[
    (-1)^{j-i}B_0(e_b e_a\mt B_0)^{j-i}.
\]
Its largest absolute entry is exactly \(M^{j-i+1}\) by evaluating at \(a,b\). The whole inverse has maximum \(M^t\). The final \(l\) block rows and the first \(l\) block columns have every entry bounded by \(M^l\).

Apply Lemma~\ref{convert}. Since \(T=N^{O(1)}\), on each side at least \(lu\) masses are bounded by \(N^{O(1)}M^l\). Their common normalizing sum is at least \(M^t\). For \(k\le tu\) choose \(l=\lceil k/u\rceil\). This gives
\[
       \log(1/p_{(k)})\ge(t-l)\log M-O(\log N).
\]
Since \((t-l)u\ge N-k-O(u+\log N)\), this proves the lower estimate. For \(k>tu\) the main term is \(O_C(N)\), so nonnegativity suffices. The upper estimate follows from \eqref{order}, since \(\Phi_q(N-k)\le (N-k)\log(q\sqrt N/2)\). \end{proof}

In particular, with fixed \(q\) and any fixed \(0<\alpha<1\), at least \(\lfloor\alpha N\rfloor\) actions on each side have probability at most \(N^{-(1-\alpha)N/2+o(N)}\). The coefficient \((1-\alpha)/2\) cannot be increased. In fact \eqref{curve} gives the entire normalized logarithmic profile with uniform error tending to zero.

\section{Values, voting weights and bimatrix games}\label{uses}
\subsection{How close can a biased game come to fairness?}
Let \(\Delta_q(n)\) be the smallest nonzero \(|2v(G)-q|\) over square grid games of order \(n\). For \(v(G)=a/b\) in lowest terms, a nonzero \(|2a-qb|\) is at least one. Hence Lemma~\ref{vertex} bounds \(\Delta_q(n)\) below by \(1/\HH_q(n)\). Both constructions give the reverse comparison with \(1/\Lambda\) by Lemma~\ref{border}. Consequently
\[
 \lim_{n\to\infty}\sqrt n\,\Delta_q(n)^{1/n}=2/q
 \quad\text{for fixed }q,\qquad
 \log(1/\Delta_q(n))=\ph(n)+O_C(\log^2(2n))
\]
in the polynomial range for the second assertion. Only the second estimate uses \cite{gap}.

\subsection{The players certify each other's voting weights}
The voting problem differs from the threshold-weight questions in Section~\ref{profilesec} in two respects. We minimize the sum of the weights and require a unique minimizing vector. For the minimum-sum problem see Kurz~\cite{kurz}. Allow a common quota and nonnegative integer weights. Call a rule self-dual if reversing all votes reverses the decision, and a voter pivotal if changing that vote alone can change the outcome. Let \(W(n)\) be the largest minimum total for a monotone self-dual weighted rule on \(n\) pivotal voters with a unique minimizing weight vector, or zero for an empty class.

\begin{proposition}
We have \(W(n)^{1/n}/\sqrt n\to1/2\). With \cite{gap},
\(\log W(n)=\Phi_1(n)+O(\log^2 n)\) for large \(n\).
\end{proposition}
\begin{proof}
For \(q=1\), the border equations give positive integer vectors \(X,Y\) since \(C_0\) is unimodular in both constructions. The sign matrix \(D=2G-J\) satisfies \(DY=D\mt X=\one\). The common sum \(\Lambda\) is odd by reducing a row modulo two. A vote \(u\in\{-1,1\}^n\) wins when \(u\mt Y>0\). There are no ties. Each row wins by one, and every column contains a plus sign by \(D\mt X=\one\). Changing that sign makes the row lose, proving pivotality.

For any other representation \(w\), even with a different quota, each winning row strictly outweighs its losing complement. Thus \(Dw\ge\one\). The other player now certifies minimality through the inequality
\[
 \one\mt w=X\mt Dw\ge X\mt\one=\Lambda .
\]
Equality forces \(Dw=\one\) by strict positivity, hence \(w=Y\). Transposition gives the second rule. This proves both lower bounds.

For the converse require \(u\mt w\ge1\) for all winning votes of a given rule. Comparing each winner to its complement proves feasibility. Every feasible point is positive by comparing the votes on either side of a pivotal change. The normals span the space because they include one vector from each antipodal pair. Until the tight normals span, move orthogonally to them in a direction decreasing some slack and stop at the first new equality. Each step increases their rank. With \(B_*\) the resulting tight sign matrix, solve \(B_*w=\one\). Subtracting the first row from all others shows that the determinant and all Cramer numerators are divisible by \(2^{n-1}\). Scaling by \(|\det B_*|/2^{n-1}\) gives integer weights with the same outcomes under majority and total at most \(n^{1+n/2}/2^{n-1}\) by the row-length bound.
\end{proof}

\subsection{Two binary payoffs}
Merely changing payoffs outside the equilibrium support would give a weak extension to bimatrix games. We give each new action positive probability. Two added actions suffice to force the players back into the core while making the total payoff nonconstant.

\begin{theorem}\label{bim}
Among \(N\times N\) bimatrix games with both payoffs binary, nonconstant total payoff and a unique fully mixed Nash equilibrium, the logarithm of the maximum simultaneous patience is
\[
               \tfrac12N\log N-N\log2+O(\log^2 N).
\]
The same estimate holds when we allow any binary bimatrix game and take the infimum of the smaller patience over its equilibria before maximizing over games. The all-size error uses \cite{gap}. The entry algorithm gives the lower bound with error \(O_A(N/\log^A N)\) independently.
\end{theorem}
\begin{proof}
\topic{The two extra actions.} Take a binary square core \(G\) of order \(N-2\) from Theorem~\ref{rank} with value \(0<v<1\), unique optimal distributions \(x,y\), and full support. Use blocks \(0,1,2\) of sizes \(N-2,1,1\). Both players maximize their own payoff, with constant blocks interpreted in their required dimensions. Set
\[
        A=\begin{pmatrix}G&0&0\\0&1&0\\0&0&1\end{pmatrix},
        \qquad
        B=\begin{pmatrix}J-G&1&0\\0&0&1\\1&0&0\end{pmatrix}.
\]
Here \(A+B\) takes both zero and one. Even strategic equivalence by positive rescaling and addition of passive payoffs is impossible. For a positive combination of \(A,B\) to be a row function plus a column function, its rectangular differences must vanish. On the core this forces equal coefficients, since \(G\) has a nonzero rectangular difference (an additive game cannot have this unique full equilibrium). On blocks \(1,2\) the rectangular difference of \(A+B\) is one.

\topic{Uniqueness.} Write \(X_i,Y_i\) for the players' block probabilities. At any equilibrium \(X_0>0\). Otherwise column 1 earns zero while another column earns a positive amount, so \(Y_1=0\). Some row earns a positive amount, since each column of \(A\) contains a one. Thus \(X_1=0\), forcing \(X_2=1,\ Y_0=1\) and contradicting row optimality. Also \(Y_0>0\), since otherwise no row inside the core is a best reply.

Conditioning both players on the core now yields its equilibrium, since outside payoffs within each block are identical. The row block payoffs are \(vY_0,Y_1,Y_2\) and the column block payoffs are \((1-v)X_0+X_2,X_0,X_1\). Column 0 is used, so \(X_2\ge vX_0>0\). It follows successively that \(Y_2>0,\ X_1\ge X_0>0,\ Y_1>0\). Equalizing yields exactly
\[
          \frac{(x,1,v)}{2+v},\qquad \frac{(y,v,v)}{1+2v}.
\]
They indeed form an equilibrium. Both retain the core's lower bound.

\topic{Upper bound.} Given any equilibrium, keep each distribution on its former support and require all previously supported opposing actions to remain best replies. These are two independent polytopes. Choose a vertex of each, obtaining another equilibrium. For each vertex, include the common best payoff as an extra variable. The same active-system determinant argument as in Section~\ref{uppersec} applies, with some inequalities now equalities. This gives the upper bound. \end{proof}

\section{Fair reachability games with one nonabsorbing state}\label{fair}
There is one nonabsorbing state. At each visit the two players simultaneously choose from \(N\) actions. The next state is win, loss or the same state, with probabilities \(W_{ij},L_{ij},1-W_{ij}-L_{ij}\) in multiples of \(1/q\). Row wants eventual win. Column wants to prevent it, so an infinite play favors column. A stationary strategy uses the same distribution at each visit. Its roundedness is the least common denominator of that distribution, or infinity if none exists.

For comparison, Chatterjee, Hansen and Ibsen-Jensen~\cite[Theorem~13]{chi} show that, for fixed \(0<\varepsilon<1/3\), both players need exponential patience for stationary \(\varepsilon\)-optimal play in the restricted three-state Purgatory Duel. That game also has just one nonabsorbing state. Our result gives no corresponding bound at fixed positive error. Here we fix the value and require exact stationary optimality. This distinction affects the upper bound. At value one half the optimality inequalities become homogeneous, so the primitive directions for the two players can be recovered from a single singular matrix.

\begin{theorem}\label{reach}
Restrict to games of value \(1/2\) admitting exact optimal stationary strategies. Define \(F_q(N)\) like \(P_q\) using those strategies. Write \(R_q(N)\) for the analogous simultaneous roundedness. For \(1\le q\le N^C\),
\[
 \log Z_q(N)=\tfrac N2\log(q\sqrt N)+O_{A,C}(N/\log^A N),\quad Z\in\{F,R\},
\]
for any fixed positive integer \(A\). The lower examples have unique fully mixed optimal stationary strategies, and deterministic transitions suffice for \(q=1\). With \cite[Corollary~2]{gap} the error improves to \(O_C(\sqrt N\log^2 N)\).
\end{theorem}
In particular both quantities for \(q=1\) (deterministic transitions) have \(N\)-th root asymptotic to \(N^{1/4}\). For fixed \(q\), the corresponding constant multiplying \(N^{1/4}\) is \(\sqrt q\).

\begin{proof}
\topic{Stationary optimality.} Put \(M=q(W-L)\). A fixed row distribution \(x\) guarantees at least half exactly when \(x\mt M\ge0\) and each opposing column gives a positive probability of absorption. Indeed the latter gives a uniform positive bound on the per-round chance of stopping even against history-dependent play. Sum the conditional win-minus-loss inequalities over visits. A violating column played forever disproves either guarantee. A fixed column strategy \(y\) guarantees row at most half exactly when \(My\le0\), by the same summation, allowing nonabsorption.

Bounding the two polytopes separately would give a full determinant for each. Instead we select a vertex for one player and find an opposing strategy among its tight constraints. We must take care here because a vertex by itself may allow play to continue forever.

\topic{The product upper bound.} Let \(X=\{x\ge0:\one\mt x=1,\ x\mt M\ge0\}\). For each opposing column choose a vertex of \(X\) with positive absorption there, for example by maximizing that linear functional. Express each vertex as a primitive nonnegative integer vector divided by its coordinate sum. Let \(a\) be the vector with largest such sum \(S\). The normalized sum of all chosen integer vectors is row optimal with denominator at most \(NS\).

At \(a\), the tight columns of \([M\ I_N]\) span \(a^\perp\) by extremality. There is a nonzero nonnegative dependence among them. Indeed an optimal \(y\) gives \(My+(-My)=0\), and every column with positive coefficient is tight by pairing with \(a\). Choose a dependence of minimal support. Its nullity on that support is one, since otherwise one can perturb along a second relation until a coefficient vanishes. Complete its columns from the tight columns to an \(N\times N\) matrix \(B\) of rank \(N-1\). Let \(b\) span its right kernel, primitive, nonnegative and zero on the additions.

The adjugate is \(cba\mt\) with \(c\) a nonzero integer, by primitivity on both sides (pair with integer vectors giving dot product one). Normalizing the coefficients of \(b\) on the \(M\) columns supplies an optimal column strategy. These coefficients cannot all vanish. Its denominator is at most \(N\max b_i\). The two denominators therefore have product at most
\[
       N^3\max a_i\max b_i\le N^3(q\sqrt{N-1})^{N-1},
\]
by the minor bound, for \(N\ge2\). Patience is at most roundedness. Taking a square root gives the asserted upper bound.

\topic{Splitting the growth equally.}
To match the square root, we want left and right null vectors of comparable size. A cut in the middle of the shift sends the two inverse recurrences in opposite directions. Orthogonality across the cut makes it possible to border the matrix with a zero corner. Figure~\ref{cutfig} shows why the cut should be central.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1.09cm,y=.89cm,font=\small]
\draw[dashed,ink!65] (5.65,-.6)--(5.65,1.65);
\foreach \i in {0,...,5}{
 \node[circle,draw=accent,fill=accent!6,minimum size=6.7mm,inner sep=.5pt] (a\i) at (\i,0){\(h_{\i}\)};
 \node[circle,draw=warm,fill=warm!6,minimum size=6.7mm,inner sep=.5pt] (b\i) at (11.3-\i,0){\(h_{\the\numexpr11-\i\relax}\)};
}
\foreach \i [evaluate=\i as \prev using int(\i-1)] in {1,...,5}{
 \draw[accent,-{Stealth}] (a\i)--(a\prev);
 \draw[warm,-{Stealth}] (b\i)--(b\prev);
}
\foreach \i/\val in {0/{b^5},1/{b^4},2/{b^3},3/{b^2},4/b,5/1}{
 \node[accent] at (\i,.78){\(\val\)};
 \node[warm] at (11.3-\i,.78){\(\val\)};
}
\node at (2.5,1.5){\(A^{-\mathsf T}h_5\)};
\node at (8.8,1.5){\(A^{-1}h_6\)};
\end{tikzpicture}
\caption{A shift on twelve directions illustrates the two recurrences. The transpose moves left and the original inverse moves right. Their supports in this basis are disjoint. Moving the cut would shorten the smaller of the two chains.}\label{cutfig}
\end{figure}

Use the groups and orthogonal directions of Section~\ref{walk} at order \(r\ge8\), choosing a tour that visits every group in each half. Begin with the Hamiltonian cycle of steps \(+1\bmod r\), then traverse all remaining edges except those of the reverse cycle, then take the reverse cycle. The middle graph is balanced and connected since steps \(2,3\) generate the cyclic group and their reverses are present. Following unused arrows until stuck gives a closed walk by balance. Splicing in closed walks at vertices with unused exits gives a tour.

Start \(A\) at the identity of order \(r^2\). In place of \eqref{block} put \(-q\widehat h_{i+1}\widehat h_i\mt\) on the same off-diagonal blocks. No pins are needed. The constants are fixed and the zero-sum restriction is \(I-bS\) with \(b=qr\). Thus \(\det A=1\). Put \(j=s/2,\ c=h_j,\ d=h_{j-1}\). Then
\[
 y=A^{-1}c=\sum_{i=j}^{s-1}b^{i-j}h_i,\qquad
 x=A^{-\mathsf T}d=\sum_{i=0}^{j-1}b^{j-1-i}h_i,\qquad d\mt y=0 .
\]
Every coordinate of both vectors is nonzero because each half visits every group and the highest power dominates the smaller powers there. Both norms in absolute sum are at least \(b^{j-1}\), by pairing with the respective end sign vectors.

\topic{Filling the remaining positions.} Choose \(r\) with \(r^2\le N-3\). To fill \(p=N-1-r^2\ge2\) positions add disjoint blocks to \(A\), extending \(c=Ay,\ d=A\mt x\). For a pair use \(A'=I_2,\ y'=(1,1),\ x'=(1,-1)\). For an odd remainder use one triple with \(A'=I_3+e_1e_2\mt,\ y'=(1,-1,1),\ x'=(-1,1,1)\) and then pairs. In both cases \(d'{}^{\mathsf T}y'=0\) and the extended entries of \(c,d\) are \(0,\pm1\).

Now form \(M_0=\left(\begin{smallmatrix}A&-c\\-d\mt&0\end{smallmatrix}\right)\), of rank \(N-1\) with right and left null vectors \((y,1),(x,1)\). Flip columns and rows by the respective signs, obtaining \(M\) with strictly positive null vectors. Take \(W=M_+/q,\ L=(-M)_+/q\), using entrywise positive parts. Every column is nonzero, so positive row play gives absorption against every column. The normalized absolute vectors are optimal by the stationary criterion. Positivity forces every opposing optimal inequality tight, and the one-dimensional kernels give uniqueness. The unit coordinates make both patience and roundedness equal to the respective totals.

Use Lemma~\ref{orders} at \(R=\lfloor\sqrt{N-3}\rfloor\) to obtain the stated error from \((j-1)\log(qr)\). With \cite[Corollary~2]{gap} we can take \(R-r=O(\log N)\), giving the smaller error. \end{proof}

\topic{An exact transfer without the fairness constraint.} If the chance to repeat is a common fixed \(\rho<1\), and conditional on stopping row wins with probability \(G_{ij}/q\), the optimal stationary distributions coincide with those of \(G\). Sum over the geometric stopping time for sufficiency and repeat a pure reply for necessity. Thus the limit in Theorem~\ref{limit} transfers unchanged to this class. The same bounds hold for roundedness at rank one by Section~\ref{uppersec}. Here \(q\) describes the conditional grid. For example \(\rho=1/2\) gives a transition grid of denominator \(2q\).

\subsection{Questions}
Can the error in \eqref{sharprate} be reduced to \(O_C(\log N)\)? This would place the answer within polynomial factors. The present proof loses more than this both in replacing the last columns and in encoding the completion. Neither loss gives a lower bound on the necessary error. A separate question is whether one game can attain \eqref{curve} with an \(o(N)\) error after replacing its main term by \(\ph(N-k)\). Our use of shorter blocks reduces the multiplier throughout the chain. Finally, can the product argument for fair games be extended to more than one nonabsorbing state when the state values are prescribed?

\appendix
\makeatletter
\renewcommand{\@seccntformat}[1]{Appendix~\csname the#1\endcsname\quad}
\makeatother
\section{Two exact binary examples}\label{example}
The script \texttt{anc/reproduce.py} constructs the payoff tables and integer masses in memory. Each certificate can be tested without trusting the code that selected the blocks. In the first example, of order \(500\), the core has size \(107\). Join the \(r=8\) and \(r=4\) blocks at maximum inverse entries and fill the last \(15\) positions with an identity. Lemma~\ref{convert} with \(h_0=8\) gives a minimum probability on both sides of \(1/S\), where
\[
\scriptstyle S=8073942398266361975273593811106362389981497045872224547331030514197.
\]

\topic{A game of order \(1{,}259\).}
In this game, each player must use hundreds of actions with probability below \(10^{-100}\). The row and column distributions come from the same payoff table. Each is the only optimal strategy for its player.
Figure~\ref{listplot} shows how the block structure survives sorting. The counts below use exact integer comparisons. For example, a row mass \(a\) contributes at threshold \(10^{-200}\) precisely when \(10^{200}a\le S\), now using the mass total of this larger game.
\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lrr@{}}
\toprule
\textsf{Probability at most}&\textsf{Row actions}&\textsf{Column actions}\\
\midrule
\(10^{-100}\)&782&864\\
\(10^{-200}\)&782&797\\
\(10^{-400}\)&510&544\\
\(10^{-600}\)&238&300\\
\bottomrule
\end{tabular}
\end{center}
\begin{figure}[!ht]\centering
\begin{tikzpicture}[font=\footnotesize]
\foreach \i in {0,100,...,700}{\draw[ink!15] (0,\i/140) node[left,ink]{\i}--(11,\i/140);}
\draw[ink] (0,5.05)--(0,0)--(11,0);
\foreach \i in {1,200,400,600,800,1000,1259}{\node[below] at (\i*11/1259,0){\i};}
\node at (5.5,-.75){Rank among positive probabilities};
\node[rotate=90] at (-1.15,2.5){\(\log_{10}(1/p_{(k)})\)};
\draw[accent,thick] (7.8,4.6)--(8.5,4.6) node[right,ink]{Row};
\draw[warm,thick,dashed] (7.8,4.15)--(8.5,4.15) node[right,ink]{Column};
\draw[accent,thick] plot coordinates {
(0.0087,4.8647) (1.9396,4.7477) (1.9571,4.7369) (2.0794,4.7369) (2.0882,3.3840) (2.2192,3.3840) (2.2280,3.3711) (2.3590,3.3711) (2.3678,3.3582) (2.4988,3.3582) (2.5075,3.3453) (2.6386,3.3453) (2.6473,3.3324) (2.7784,3.3324) (2.7871,3.3195) (2.9182,3.3195) (2.9269,3.3066) (3.0580,3.3066) (3.0667,3.2937) (3.1978,3.2937) (3.2065,3.2808) (3.3376,3.2808) (3.3463,3.2679) (3.4774,3.2679) (3.4861,3.2550) (3.6172,3.2550) (3.6259,3.2421) (3.7569,3.2421) (3.7657,3.2292) (3.8967,3.2292) (3.9055,3.2163) (4.0365,3.2163) (4.0453,3.2099) (4.1763,3.2098) (4.1851,3.2034) (4.4559,3.1969) (4.4647,1.8440) (4.5957,1.8440) (4.6044,1.8311) (4.7355,1.8311) (4.7442,1.8182) (4.8753,1.8182) (4.8840,1.8053) (5.0151,1.8053) (5.0238,1.7924) (5.1549,1.7924) (5.1636,1.7795) (5.2947,1.7795) (5.3034,1.7666) (5.4345,1.7666) (5.4432,1.7537) (5.5743,1.7537) (5.5830,1.7408) (5.7141,1.7408) (5.7228,1.7279) (5.8539,1.7279) (5.8626,1.7150) (5.9936,1.7150) (6.0024,1.7021) (6.1334,1.7021) (6.1422,1.6892) (6.2732,1.6892) (6.2820,1.6763) (6.4130,1.6763) (6.4218,1.6699) (6.5528,1.6698) (6.5616,1.6634) (6.8324,1.6570) (6.8411,0.3041) (6.9722,0.3041) (6.9809,0.2912) (7.1120,0.2912) (7.1207,0.2783) (7.2518,0.2783) (7.2605,0.2654) (7.3916,0.2654) (7.4003,0.2525) (7.5314,0.2525) (7.5401,0.2396) (7.6712,0.2396) (7.6799,0.2267) (7.8110,0.2267) (7.8197,0.2138) (7.9508,0.2138) (7.9595,0.2009) (8.0905,0.2009) (8.0993,0.1880) (8.2303,0.1880) (8.2391,0.1751) (8.3701,0.1751) (8.3789,0.1622) (8.5099,0.1622) (8.5187,0.1493) (8.6497,0.1493) (8.6585,0.1364) (8.7895,0.1364) (8.7983,0.1300) (8.9293,0.1299) (8.9380,0.1235) (9.1041,0.1235) (11.0000,0.0043)};
\draw[warm,thick,dashed] plot coordinates {
(0.0087,4.8647) (0.7776,4.8166) (1.2407,4.8165) (2.3590,4.7477) (2.3678,4.6143) (2.3765,4.5885) (2.3852,4.5885) (2.3940,4.5756) (2.4202,4.5756) (2.4289,4.5627) (2.4901,4.5627) (2.4988,4.4337) (2.5075,4.4079) (2.5163,4.4079) (2.5250,4.3950) (2.5512,4.3950) (2.5600,4.3821) (2.6211,4.3821) (2.6299,4.2660) (2.6386,4.2402) (2.6473,4.2402) (2.6561,4.2273) (2.6823,4.2273) (2.6910,4.2144) (2.7522,4.2144) (2.7609,4.1111) (2.7697,4.0853) (2.7784,4.0853) (2.7871,4.0725) (2.8133,4.0724) (2.8221,4.0596) (2.8832,4.0595) (2.8920,3.9692) (2.9007,3.9434) (2.9095,3.9434) (2.9182,3.9306) (2.9444,3.9305) (2.9531,3.9177) (3.0143,3.9176) (3.0230,3.8402) (3.0318,3.8144) (3.0405,3.8144) (3.0492,3.8016) (3.0755,3.8015) (3.0842,3.7887) (3.1454,3.7886) (3.1541,3.7241) (3.1628,3.6983) (3.1716,3.6983) (3.1803,3.6855) (3.2065,3.6854) (3.2153,3.6726) (3.2764,3.6725) (3.2851,3.6209) (3.2939,3.5951) (3.3026,3.5951) (3.3114,3.5822) (3.3376,3.5822) (3.3463,3.5693) (3.4075,3.5693) (3.4162,3.5306) (3.4249,3.5048) (3.4337,3.5048) (3.4424,3.4919) (3.4686,3.4919) (3.4774,3.4790) (3.5385,3.4790) (3.5560,3.4274) (3.5647,3.4274) (3.5735,3.4145) (3.5997,3.4145) (3.6084,3.4016) (3.6696,3.4016) (3.7133,3.3629) (3.7220,3.3629) (3.7395,3.3500) (3.7657,3.3500) (3.7832,3.3371) (3.8443,3.3371) (3.8531,3.3113) (3.8618,3.3113) (3.8705,3.2984) (3.8967,3.2984) (3.9055,3.2855) (3.9666,3.2855) (4.0278,3.2597) (4.0540,3.2597) (4.0802,3.2468) (4.1414,3.2468) (4.1851,3.2339) (4.2113,3.2339) (4.2200,3.2275) (4.2462,3.2275) (4.2550,3.2210) (4.3161,3.2210) (4.3249,3.2146) (4.3948,3.2145) (4.4035,3.2081) (4.4821,3.2034) (4.5957,3.2034) (4.6044,3.0743) (4.6132,3.0485) (4.6219,3.0485) (4.6307,3.0357) (4.6569,3.0356) (4.6656,3.0228) (4.7268,3.0227) (4.7355,2.8937) (4.7442,2.8679) (4.7530,2.8679) (4.7617,2.8551) (4.7879,2.8550) (4.7967,2.8422) (4.8578,2.8421) (4.8666,2.7260) (4.8753,2.7002) (4.8840,2.7002) (4.8928,2.6873) (4.9190,2.6873) (4.9277,2.6744) (4.9889,2.6744) (4.9976,2.5712) (5.0064,2.5454) (5.0151,2.5454) (5.0238,2.5325) (5.0500,2.5325) (5.0588,2.5196) (5.1199,2.5196) (5.1287,2.4293) (5.1374,2.4035) (5.1461,2.4035) (5.1549,2.3906) (5.1811,2.3906) (5.1898,2.3777) (5.2510,2.3777) (5.2597,2.3003) (5.2685,2.2744) (5.2772,2.2744) (5.2859,2.2616) (5.3122,2.2615) (5.3209,2.2487) (5.3820,2.2486) (5.3908,2.1841) (5.3995,2.1583) (5.4083,2.1583) (5.4170,2.1455) (5.4432,2.1454) (5.4519,2.1326) (5.5131,2.1325) (5.5218,2.0809) (5.5306,2.0551) (5.5393,2.0551) (5.5481,2.0423) (5.5743,2.0422) (5.5830,2.0294) (5.6442,2.0293) (5.6529,1.9906) (5.6616,1.9648) (5.6704,1.9648) (5.6791,1.9520) (5.7053,1.9519) (5.7141,1.9391) (5.7752,1.9390) (5.7927,1.8874) (5.8014,1.8874) (5.8102,1.8746) (5.8364,1.8745) (5.8451,1.8617) (5.9063,1.8616) (5.9500,1.8229) (5.9587,1.8229) (5.9762,1.8101) (6.0024,1.8100) (6.0199,1.7971) (6.0810,1.7971) (6.0898,1.7713) (6.0985,1.7713) (6.1072,1.7584) (6.1334,1.7584) (6.1422,1.7455) (6.2033,1.7455) (6.2645,1.7197) (6.2907,1.7197) (6.3169,1.7068) (6.3781,1.7068) (6.4218,1.6939) (6.4480,1.6939) (6.4567,1.6875) (6.4829,1.6875) (6.4917,1.6810) (6.5528,1.6810) (6.5616,1.6746) (6.6315,1.6746) (6.6402,1.6681) (6.7188,1.6635) (6.8324,1.6634) (6.8411,1.5344) (6.8499,1.5086) (6.8586,1.5086) (6.8674,1.4957) (6.8936,1.4957) (6.9023,1.4828) (6.9635,1.4828) (6.9722,1.3537) (6.9809,1.3279) (6.9897,1.3279) (6.9984,1.3151) (7.0246,1.3150) (7.0334,1.3022) (7.0945,1.3021) (7.1033,1.1860) (7.1120,1.1602) (7.1207,1.1602) (7.1295,1.1474) (7.1557,1.1473) (7.1644,1.1345) (7.2256,1.1344) (7.2343,1.0312) (7.2431,1.0054) (7.2518,1.0054) (7.2605,0.9926) (7.2867,0.9925) (7.2955,0.9797) (7.3566,0.9796) (7.3654,0.8893) (7.3741,0.8635) (7.3828,0.8635) (7.3916,0.8506) (7.4178,0.8506) (7.4265,0.8377) (7.4877,0.8377) (7.4964,0.7603) (7.5052,0.7345) (7.5139,0.7345) (7.5226,0.7216) (7.5488,0.7216) (7.5576,0.7087) (7.6187,0.7087) (7.6275,0.6442) (7.6362,0.6184) (7.6450,0.6184) (7.6537,0.6055) (7.6799,0.6055) (7.6886,0.5926) (7.7498,0.5926) (7.7585,0.5410) (7.7673,0.5152) (7.7760,0.5152) (7.7847,0.5023) (7.8110,0.5023) (7.8197,0.4894) (7.8809,0.4894) (7.8896,0.4507) (7.8983,0.4249) (7.9071,0.4249) (7.9158,0.4120) (7.9420,0.4119) (7.9508,0.3991) (8.0119,0.3990) (8.0294,0.3474) (8.0381,0.3474) (8.0469,0.3346) (8.0731,0.3345) (8.0818,0.3217) (8.1430,0.3216) (8.1867,0.2829) (8.1954,0.2829) (8.2129,0.2701) (8.2391,0.2700) (8.2566,0.2572) (8.3177,0.2571) (8.3264,0.2313) (8.3352,0.2313) (8.3439,0.2185) (8.3701,0.2184) (8.3789,0.2056) (8.4400,0.2055) (8.5012,0.1798) (8.5274,0.1797) (8.5536,0.1669) (8.6148,0.1668) (8.6585,0.1540) (8.6847,0.1540) (8.6934,0.1475) (8.7196,0.1475) (8.7284,0.1411) (8.7895,0.1410) (8.7983,0.1346) (8.8681,0.1346) (8.8769,0.1282) (8.9555,0.1235) (9.1041,0.1235) (11.0000,0.0043)};
\end{tikzpicture}
\caption{The two sorted lists for the same binary game. A height of \(200\) means probability \(10^{-200}\). The three blocks give three distinct ranges of decay. Their boundaries differ between players even though the smallest probabilities agree.}\label{listplot}
\end{figure}
\topic{Reconstructing the example.} Three copies of the \(r=16\) block of order \(272\) are joined as in Section~\ref{assembly}. Two identity coordinates give a core of order \(818\). With \(h_0=9\) the conversion adds \(441\) coordinates, giving \(1{,}259\) in total. The example illustrates the block construction at a finite size. It makes no claim to attain a finite maximum.

\topic{Checking either certificate.} Let \(S\) be the common sum of the generated integer vectors \(x,y\). In the larger example it has \(682\) decimal digits. The checker tests \(x\mt G=(S+1)\one\mt/2,\ Gy=(S+1)\one/2\), positivity and minimum one. It checks \(2G-J\) for nonsingularity by subtracting the first row from every other row, dividing those differences by two and verifying full rank modulo two. This establishes uniqueness directly from the payoff table and integer vectors, without assuming the generation procedure is correct.

\topic{Reproduction.}
From \texttt{anc/}, run \texttt{python3 reproduce.py} with NumPy installed. The script constructs and verifies both games, prints the mass totals and recomputes the counts above. It needs no input files beyond the source code. Run \texttt{python3 check\_rank.py} with NumPy and SymPy to test the prescribed-rank construction. Use ordinary Python with assertions enabled. These finite tests check implementations and examples. The asymptotic estimates follow from the proofs above.
\end{document}